\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs,xcolor}
\usepackage{tikz}
\definecolor{ink}{HTML}{133B52}
\definecolor{sea}{HTML}{00796F}
\definecolor{brick}{HTML}{AA4927}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Bond and cluster fluctuations in critical random-cluster simulations},pdfauthor={Yan Ru Pei},pdfkeywords={random clusters, percolation, Monte Carlo}}

\newcommand{\Var}{\operatorname{Var}}

\newcommand{\paperhead}[1]{%
\noindent{\small\textsf{\color{sea}\textbf{COMPUTATIONAL PHYSICS}\hfill 17 DECEMBER 2026}}\par
\vspace{4pt}\hrule height 0.6pt\vspace{13pt}
{\raggedright\color{ink}\Large\bfseries #1\par}
\vspace{7pt}\noindent Yan Ru Pei\quad {\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}\par\vspace{7pt}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\begin{document}
\paperhead{Bond and cluster fluctuations in critical random-cluster simulations}

\begin{abstract}
On a critical random-cluster graph, how much does the choice of observable
change the apparent persistence of fluctuations? We compare the open-bond
count $M$ and the combination $X=K+M/2$, where $K$ counts clusters. In
224 runs with $q>1$, the normalized block variance of $M$ exceeded that
of $X$ in every run, at all three block lengths. For $q=4$ on the
$64\times64$ torus, the median paired ratio at 256 sweeps was 16.49
under Chayes--Machta and 38.20 under Swendsen--Wang. The variation with
block length is substantial. These are finite-window comparisons.
\end{abstract}

\section{Two directions in the same graph}
Write the random-cluster weight as $q^K v^M$, with $v=p/(1-p)$ and
isolated sites included in $K$. Its logarithm changes at rate $M$ with
respect to $\log v$ at fixed $q$. Along the self-dual curve $v=\sqrt q$
it changes at rate $X$ with respect to $\log q$. Thus two natural ways to
move in parameter space suggest two observables on exactly the same
graphs. Opening a bond raises $M$ by one. It changes $X$ by $-1/2$
if it joins two components and by $+1/2$ otherwise. This cancellation
motivates a test of the time dependence of $X$. It does not determine it.

The static combination occurs in finite-size studies of the Potts
model \cite{Hu}. Detailed work on critical dynamics includes the
Chayes--Machta (CM) \cite{GO} and Swendsen--Wang (SW) \cite{SS}
algorithms. Here we focus on comparisons within a single trajectory.

\section{A paired measurement}
Divide a series $Y$ of $n=16{,}384$ sweeps into consecutive disjoint blocks
of size $b$. Write $\overline Y_j$ for their means, and let $S^2$ be the
sample variance, with denominator one less than the number of inputs.
Compute
\[
 H_b(Y)=\frac{b\,S^2(\overline Y_1,\ldots,\overline Y_{n/b})}
                 {S^2(Y_1,\ldots,Y_n)},\qquad R_b=\frac{H_b(M)}{H_b(X)} .
\]
Both observables use the same blocks. Normalization removes the marginal
variance scale. For a stationary process of positive finite variance and
autocorrelation $\rho_Y$, counting equal-lag pairs gives
\[
 \frac{b\Var(\overline Y_1)}{\Var(Y_1)}
 =1+2\sum_{k=1}^{b-1}(1-k/b)\rho_Y(k).
\]
The empirical ratio can be biased, particularly when the block means are
correlated. We chose $b=256$ as primary and $64,1024$ for sensitivity.
\newpage

\section{Measurements on periodic squares}
We set $p=\sqrt q/(1+\sqrt q)$ and discarded 4,096 sweeps before
recording one graph per sweep. CM starts with no bonds, marks each
component independently with probability $1/q$, then redraws edges
between marked sites at probability $p$. SW starts from independent
uniform colors, samples bonds at probability $p$ between equal colors
only, then independently recolors each component uniformly. We measure
the bond graph from that update. There are eight distinct seeds per
setting. Every paired ratio is formed before taking the median.

\begin{table}[h!]\centering
\caption{Run medians. $H_M,H_X$ use $b=256$. The next three columns
give median ratios. $W$ counts runs with $R_{256}>1$ out of eight.
$D_M,D_X$ give median absolute differences of half-series means in
units of each series' sample standard deviation.}
\smallskip
\setlength{\tabcolsep}{4.1pt}\scriptsize
\begin{tabular}{@{}lrrrrrrrrrr@{}}
\toprule
 & $q$ & $L$ & $H_M$ & $H_X$ & $R_{64}$ & $R_{256}$ & $R_{1024}$ & $W$ & $D_M$ & $D_X$\\
\midrule
CM & 1 & 8 & 0.954 & 0.928 & 1.059 & 1.072 & 1.045 & 5 & 0.0073 & 0.0117 \\
CM & 1 & 16 & 1.013 & 1.021 & 0.981 & 1.043 & 1.025 & 4 & 0.0167 & 0.0093 \\
CM & 1 & 32 & 1.008 & 0.986 & 0.989 & 1.018 & 1.128 & 4 & 0.0046 & 0.0137 \\
CM & 1 & 64 & 0.985 & 0.818 & 1.053 & 1.223 & 1.413 & 6 & 0.0196 & 0.0171 \\
\addlinespace[2pt]
CM & 2 & 8 & 8.933 & 3.086 & 3.159 & 3.024 & 2.693 & 8 & 0.0262 & 0.0292 \\
CM & 2 & 16 & 10.765 & 3.592 & 3.083 & 3.149 & 4.314 & 8 & 0.0149 & 0.0182 \\
CM & 2 & 32 & 15.761 & 3.517 & 3.661 & 4.712 & 5.415 & 8 & 0.0413 & 0.0287 \\
CM & 2 & 64 & 15.666 & 2.964 & 4.689 & 5.125 & 5.343 & 8 & 0.0093 & 0.0365 \\
\addlinespace[2pt]
CM & 2.5 & 8 & 17.890 & 4.562 & 3.650 & 3.847 & 3.640 & 8 & 0.0573 & 0.0288 \\
CM & 2.5 & 16 & 22.618 & 4.321 & 4.443 & 5.226 & 7.147 & 8 & 0.0783 & 0.0235 \\
CM & 2.5 & 32 & 30.050 & 4.867 & 5.664 & 7.253 & 8.864 & 8 & 0.0252 & 0.0193 \\
CM & 2.5 & 64 & 42.886 & 5.070 & 6.378 & 8.572 & 8.158 & 8 & 0.0647 & 0.0395 \\
\addlinespace[2pt]
CM & 3 & 8 & 31.641 & 5.353 & 4.472 & 6.180 & 6.192 & 8 & 0.0813 & 0.0208 \\
CM & 3 & 16 & 43.845 & 5.261 & 5.395 & 8.129 & 9.176 & 8 & 0.1080 & 0.0284 \\
CM & 3 & 32 & 59.877 & 6.917 & 5.793 & 10.123 & 18.154 & 8 & 0.1369 & 0.0211 \\
CM & 3 & 64 & 84.775 & 6.644 & 6.983 & 12.885 & 14.507 & 8 & 0.1545 & 0.0198 \\
\addlinespace[2pt]
CM & 4 & 8 & 60.833 & 9.392 & 4.579 & 6.850 & 6.119 & 8 & 0.1202 & 0.0165 \\
CM & 4 & 16 & 102.111 & 9.988 & 5.168 & 9.604 & 14.146 & 8 & 0.1519 & 0.0252 \\
CM & 4 & 32 & 142.643 & 11.801 & 5.472 & 12.204 & 22.794 & 8 & 0.2100 & 0.0384 \\
CM & 4 & 64 & 186.472 & 11.648 & 5.819 & 16.488 & 29.152 & 8 & 0.3608 & 0.0246 \\
\addlinespace[2pt]
SW & 2 & 8 & 4.213 & 1.091 & 3.729 & 3.983 & 3.932 & 8 & 0.0264 & 0.0116 \\
SW & 2 & 16 & 4.610 & 1.130 & 4.379 & 4.299 & 3.915 & 8 & 0.0117 & 0.0080 \\
SW & 2 & 32 & 6.375 & 1.181 & 5.184 & 6.223 & 5.133 & 8 & 0.0164 & 0.0076 \\
SW & 2 & 64 & 8.145 & 1.379 & 6.153 & 6.113 & 6.685 & 8 & 0.0255 & 0.0059 \\
\addlinespace[2pt]
SW & 3 & 8 & 9.905 & 1.155 & 8.307 & 8.997 & 7.841 & 8 & 0.0275 & 0.0129 \\
SW & 3 & 16 & 15.632 & 1.412 & 10.045 & 11.726 & 9.144 & 8 & 0.0461 & 0.0202 \\
SW & 3 & 32 & 26.005 & 1.346 & 14.926 & 21.611 & 18.021 & 8 & 0.0263 & 0.0205 \\
SW & 3 & 64 & 32.038 & 1.580 & 16.400 & 20.295 & 17.625 & 8 & 0.0675 & 0.0161 \\
\addlinespace[2pt]
SW & 4 & 8 & 17.691 & 1.496 & 9.953 & 11.238 & 15.611 & 8 & 0.0489 & 0.0112 \\
SW & 4 & 16 & 33.353 & 1.669 & 13.591 & 19.853 & 13.616 & 8 & 0.1216 & 0.0134 \\
SW & 4 & 32 & 59.309 & 2.092 & 17.766 & 25.618 & 32.118 & 8 & 0.0933 & 0.0155 \\
SW & 4 & 64 & 87.285 & 2.297 & 19.727 & 38.199 & 58.393 & 8 & 0.1268 & 0.0220 \\
\bottomrule
\end{tabular}
\end{table}

\noindent At $q=1$, CM redraws the whole graph independently. The exact
variance of $M$ per site is $1/2$ since there are $2L^2$ independent
fair bonds. The median observed value over 32 runs was 0.5014. The
primary ratios fluctuate around one in this control, with 19 of 32 above
one. For $q>1$ the smallest individual ratios across all 224 runs were
2.34, 1.92 and 1.38 in order of increasing block length.

\newpage
\section{The block length matters}
\begin{figure}[h!]\centering
\begin{tikzpicture}[x=1.12cm,y=.055cm,font=\small]
\foreach \y in {0,20,40,60}{
 \draw[ink!15] (-.65,\y)--(9.32,\y);
 \node[left] at (-.65,\y) {$\y$};}
\foreach \x/\l in {.44/8,3.04/16,5.64/32,8.24/64}{
 \node[below] at (\x,0) {$L=\l$};}
\draw[sea,line width=.9pt] (-0.195,4.579)--(0,6.850)--(0.195,6.119);
\fill[sea] (0,6.850) circle (2pt);
\draw[sea,fill=white] (-0.195,4.579) circle (1.6pt) (0.195,6.119) circle (1.6pt);
\draw[sea,line width=.9pt] (2.405,5.168)--(2.6,9.604)--(2.795,14.146);
\fill[sea] (2.6,9.604) circle (2pt);
\draw[sea,fill=white] (2.405,5.168) circle (1.6pt) (2.795,14.146) circle (1.6pt);
\draw[sea,line width=.9pt] (5.005,5.472)--(5.2,12.204)--(5.395,22.794);
\fill[sea] (5.2,12.204) circle (2pt);
\draw[sea,fill=white] (5.005,5.472) circle (1.6pt) (5.395,22.794) circle (1.6pt);
\draw[sea,line width=.9pt] (7.605,5.819)--(7.8,16.488)--(7.995,29.152);
\fill[sea] (7.8,16.488) circle (2pt);
\draw[sea,fill=white] (7.605,5.819) circle (1.6pt) (7.995,29.152) circle (1.6pt);
\draw[brick,line width=.9pt] (0.685,9.953)--(0.88,11.238)--(1.075,15.611);
\fill[brick] (0.88,11.238) circle (2pt);
\draw[brick,fill=white] (0.685,9.953) circle (1.6pt) (1.075,15.611) circle (1.6pt);
\draw[brick,line width=.9pt] (3.285,13.591)--(3.48,19.853)--(3.675,13.616);
\fill[brick] (3.48,19.853) circle (2pt);
\draw[brick,fill=white] (3.285,13.591) circle (1.6pt) (3.675,13.616) circle (1.6pt);
\draw[brick,line width=.9pt] (5.885,17.766)--(6.08,25.618)--(6.275,32.118);
\fill[brick] (6.08,25.618) circle (2pt);
\draw[brick,fill=white] (5.885,17.766) circle (1.6pt) (6.275,32.118) circle (1.6pt);
\draw[brick,line width=.9pt] (8.485,19.727)--(8.68,38.199)--(8.875,58.393);
\fill[brick] (8.68,38.199) circle (2pt);
\draw[brick,fill=white] (8.485,19.727) circle (1.6pt) (8.875,58.393) circle (1.6pt);
\node[sea] at (1.5,68) {\textbf{CM}\quad left};
\node[brick] at (6.4,68) {\textbf{SW}\quad right};
\end{tikzpicture}
\caption{Median $R_b$ at $q=4$. Each line joins three block lengths
from left to right, 64, 256 (filled) and 1,024 sweeps. The lines
show how the ratio changes with the window length.}
\end{figure}
At $q=4$ and $L=64$, the CM median ratio grows from 5.82 to 29.15
across the windows. For SW the corresponding range is 19.73 to 58.39.
Long windows admit larger lags, but at $b=1024$ only 16 blocks remain.
A single window would obscure the dependence of the comparison on this
choice. At other settings even the ordering across windows can change.
For example, the SW median at $q=3$, $L=32$ peaks at the middle window.

The largest median standardized half-series shift for $M$ was 0.361 in
the $q=4$, $L=64$ CM runs. For $X$ in that setting it was 0.025.
The smaller value for $X$ gives no assurance that the bond series has
equilibrated. We used one initialization scheme per algorithm and
cannot separate slow stationary fluctuations from residual transients.
The results provide no estimate of an asymptotic dynamic exponent.

The practical consequence is to check time dependence for the observable
one will actually report. The CM source trajectories also enter
\emph{Choosing a step in continuous $q$ for random-cluster reweighting}.
That study asks how unevenly a change of measure weights the sampled
graphs. Its overlap statistic contains no information about their order.

\paragraph{Reproduction.}
The \href{https://github.com/PeaBrane/peapods/tree/caf12c225750b796076741cb35a94e3da89a94ee/validation/fk_critical}{Peapods study directory} at commit\newline
\texttt{caf12c225750b796076741cb35a94e3da89a94ee}
includes the seeds, code, run summaries, checksums and a table guide.
The script \texttt{summary.py} reproduces the tables from \texttt{runs.csv}
using only standard Python. A fresh build reproduced the run file byte for
byte on the reference platform.

\paragraph{AI assistance.} OpenAI Codex contributed to the study design,
code, analysis and writing.


\begin{thebibliography}{9}\footnotesize
\bibitem{Hu} C.-K. Hu, J.-A. Chen, N. Sh. Izmailian and P. Kleban. Geometry, thermodynamics, and finite-size corrections in the critical Potts model. \arx{cond-mat/9905203}.
\bibitem{GO} T. M. Garoni, G. Ossola, M. Polin and A. D. Sokal. Dynamic critical behavior of the Chayes--Machta algorithm for the random-cluster model. I. Two dimensions. \arx{1105.0373}.
\bibitem{SS} J. Salas and A. D. Sokal. Dynamic critical behavior of the Swendsen--Wang algorithm. The two-dimensional 3-state Potts model revisited. \arx{hep-lat/9605018}.
\end{thebibliography}
\end{document}